\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,xcolor,fancyhdr}
\usepackage[margin=1.04in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\definecolor{ink}{HTML}{182E43}
\definecolor{teal}{HTML}{10635E}
\definecolor{slate}{HTML}{455C6D}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Sharp one-sided interval probabilities for log-concave densities},pdfauthor={Joshua Wicoff},pdfkeywords={log-concavity, extremal probability, one-sided concentration, truncated exponential}}
\fancypagestyle{first}{\fancyhead{}}

\newcommand{\sect}[2]{\par\addvspace{9pt}{\raggedright\large\bfseries\color{ink}#1\quad #2\par}\nobreak}
\newcommand{\lead}[1]{\textbf{\color{ink}#1.}\enspace}
\newcommand{\fin}{\unskip\nobreak\hfill\(\square\)}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\thispagestyle{first}
\begingroup\centering
{\LARGE\bfseries\color{ink} Sharp one-sided interval probabilities\\[3pt] for log-concave densities\par}
\vspace{4pt}
{\large Joshua Wicoff\par}
{\small Independent Researcher\quad$\cdot$\quad
\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\quad$\cdot$\quad\href{https://joshuawicoff.com/contact/}{Contact}\par}
\endgroup
\begingroup\small
\lead{Abstract}For every $d>0$ we determine the minimum of $\mathbb P(0<X<d)$ among real log-concave laws with mean zero and variance one. The unique minimizing law is a standardized exponential truncated to a finite interval. Its truncation parameter is a strictly increasing real analytic function of the width. This refutes the proposed exponential formula in Pinelis's Conjecture 1.3 for every finite $d>0$. The proof varies the log density at an arbitrary minimizer. Any interior curvature forces four sign changes in the first variation, which contradict the second moment constraint.
\par\endgroup

\sect{1}{The sharp bound}
Let $\mathcal L$ be the class of real random variables with a log-concave density, mean zero and variance one. We identify densities that agree almost everywhere and use the continuous version on the interior of the support. For $d>0$ put
\[
 C(d)=\inf_{X\in\mathcal L}\mathbb P(0<X<d).
\]
For $0<t<\infty$ let $U_t$ have density $e^{-u}/(1-e^{-t})$ on $(0,t)$ and zero elsewhere. Integration gives its mean $m_t$ and standard deviation $s_t>0$ via
\[
 m_t=1-\frac{t}{e^t-1},\qquad s_t^2=1-\frac{t^2 e^t}{(e^t-1)^2}.
\]
\lead{Theorem 1}For every finite $d>0$,
\begin{equation}
 C(d)=\min_{0<t<\infty}\frac{e^{-m_t}-\exp(-\min\{t,m_t+d s_t\})}{1-e^{-t}} .
\end{equation}
The minimum in (1) is attained at a unique $t=t(d)$, with $m_t+d s_t<t$. The unique minimizing law is that of $(U_t-m_t)/s_t$ at this parameter. The map $d\mapsto t(d)$ is a real analytic bijection of $(0,\infty)$ onto itself with positive derivative.

In particular, the centered untruncated exponential and the standardized uniform distribution both give strictly larger interval probabilities for every finite $d>0$. Section 6 gives a monotone equation for the parameter.

Pinelis \cite[Conjecture 1.3]{P} proposed the centered exponential value $(1-e^{-d})/e$ and the minimum density $1/e$ at zero. Both fail already for the uniform law on $[-\sqrt3,\sqrt3]$. Indeed, at $d=1/4$ we have
\[
 \mathbb P(0<X<1/4)=\frac1{8\sqrt3}<\frac4{55}<\frac{1-e^{-1/4}}e,
 \qquad f(0)=\frac1{\sqrt{12}}<\frac1e .
\]
Here $e^{1/4}>5/4$ and $e<11/4$. The sharp density bound follows from Fradelizi \cite{F}, as recalled in \S5. The proved bounds in \cite[Theorem 1.1 and Corollary 1.2]{P} are unaffected.

\newpage
\sect{2}{Existence and the positions of the cuts}
\lead{Related work}Pinelis \cite{P2} studies sharp single-tail probabilities. His general reduction, used by Grechuk and Zabarankin \cite[Proposition 4.1]{GZ} for the interval $(-a,b)$ with $a,b>0$, gives an optimizer with at most two affine pieces in its log density for suitable objectives. The indicator of $(0,d)$ is bounded and lower semicontinuous as well. A reduction to one such optimizer would still leave the equality cases to determine.

We adapt the moving endpoints and separate moment conditions of \cite[\S4, especially Theorem 4.4]{GZ} to an interval with one endpoint at the mean. We work directly with any minimizing law and allow arbitrary curvature of its log density. The following compactness argument makes the proof independent of the finite-dimensional reduction.

\lead{Attainment}For $X\in\mathcal L$ write $S(x)=\mathbb P(X>x)$. Log-concavity of the law implies log-concavity of $S$ by applying the defining inequality for measures to two half-lines. We use the equivalence of measure and density log-concavity in full dimension and closure of log-concave measures under weak limits \cite[Theorem 2.7 and Proposition 3.6]{SW}.

The second moment gives $S(-2)\ge3/4$ and $S(2)\le1/4$. Extending the secant of $\log S$ from $-2$ to $2$ gives, for $x\ge2$,
\[
 S(x)\le \tfrac14\,3^{-(x-2)/4}.
\]
This is immediate if $S(2)=0$. Applying the same argument to $-X$ controls both tails. A minimizing sequence is tight and has uniformly integrable squares. A weakly convergent subsequence therefore has a limit of mean zero and variance one. The limit is log-concave and nondegenerate, hence has a log-concave density. It gives no mass to either endpoint, so the interval probabilities converge to $C(d)$.

\lead{Both cuts are interior}Fix a minimizer with density $f$ positive on the interior $(A,B)$ of its support. Write $C=C(d)$. Centering gives $A<0<B$. Since $S(X)$ is uniform on $(0,1)$, Jensen's inequality gives
\[
 \log S(0)\ge \mathbb E\log S(X)=-1 .
\]
For a unit exponential $Y$, the law of $Y-1$ belongs to $\mathcal L$, whence
\begin{equation}
 C\le (1-e^{-d})/e<1/e<3/8.
\end{equation}
Thus $S(d)=S(0)-C>0$ and $A<0<d<B$. In particular $f$ is continuous and strictly positive at both $0$ and $d$.

\newpage
\sect{3}{The first variation at an arbitrary minimizer}
Let $h$ be continuous with at most linear growth. Tilt the density to
\[
 f_\epsilon(x)=\frac{f(x)e^{\epsilon h(x)}}{\int f(u)e^{\epsilon h(u)}\dd u}
\]
and denote its mean and standard deviation by $\mu_\epsilon$ and $\sigma_\epsilon$. After standardization the interval probability is
\[
 I(\epsilon)=\int_{\mu_\epsilon}^{\mu_\epsilon+d\sigma_\epsilon} f_\epsilon(x)\dd x .
\]
The exponential tail bound in \S2 justifies differentiation of all needed moments at zero. Since $\mu_0=0$ and $\sigma_0=1$,
\[
 \mu'_0=\int x h(x) f(x)\dd x,\qquad
 \sigma'_0=\tfrac12\int (x^2-1)h(x)f(x)\dd x.
\]
The change of the two endpoints contributes $(f(d)-f(0))\mu'_0+d f(d)\sigma'_0$. The derivative at fixed endpoints includes the change of normalizing constant. Together these give
\begin{equation}
 I'(0)=\int h(x)W(x) f(x)\dd x,\qquad W(x)=\mathbf1_{(0,d)}(x)+Q(x),
\end{equation}
where
\[
 Q(x)=-C+\alpha x+\lambda(x^2-1),\qquad
 \alpha=f(d)-f(0),\qquad \lambda=\tfrac12 d f(d)>0 .
\]
Write $g=Wf$. Directly $\int g=0$, and $\int xg(x)\dd x=0$ by the admissible two-sided tilt $h(x)=x$. Here and below, whenever the tilted density is log-concave, its standardization belongs to $\mathcal L$ and hence $I(\epsilon)\ge I(0)$.

\lead{Hinge variations}Write $z_+=\max(z,0)$. For each $c\in(A,B)$ the tilt $h(x)=-(x-c)_+$ preserves log-concavity for $\epsilon\ge0$. Thus (3) gives
\begin{equation}
 D(c):=\int (x-c)_+g(x)\dd x=\int(c-x)_+g(x)\dd x\le0 .
\end{equation}
The two integrals agree by the two vanishing moments. If $B=\infty$, then for sufficiently large $c>d$ the first integral is positive because $Q$ has positive leading coefficient. The second integral likewise rules out $A=-\infty$.

Now $Q(B)>0$ would give the same contradiction for $c$ sufficiently close to $B$ from the left. At $A$ use the other integral. Consequently $Q(A),Q(B)\le0$ and strict convexity gives
\begin{equation}
 Q(x)<0\qquad(A<x<B).
\end{equation}

\newpage
\sect{4}{Excluding all interior curvature}
The concavity of $\log f$ on $(A,B)$ means that $\nu=-(\log f)''$ in the sense of distributions is a nonnegative locally finite measure. Suppose it is nonzero. Choose a compact subinterval $K\subset(A,B)$ with $0<\nu(K)<\infty$, and put
\[
 h(x)=\int_K (x-c)_+\,\nu(\dd c).
\]
This continuous function grows at most linearly. Its second derivative is $\nu|_K$, so for $0\le\epsilon\le1$ the second derivative of $\log f+\epsilon h$ remains nonpositive. The resulting tilt, extended by zero outside $(A,B)$, is log-concave. Thus by (3), Fubini and (4),
\[
 0\le I'(0)=\int_K D(c)\,\nu(\dd c)\le0 .
\]
In particular, $D(c)=0$ at some interior $c$. It is a maximum and $D$ is differentiable, with $D'(c)=-\int_c^B g(x)\dd x$. Hence
\begin{equation}
 \int_c^B g(x)\dd x=\int_c^B xg(x)\dd x=0.
\end{equation}
The same two moments vanish on $(A,c)$ by subtraction. This argument also covers singular curvature measures.

\lead{Four sign changes}On either side of $c$ the function $g$ must change sign at least twice. It is nonzero almost everywhere there. With no sign change its integral could not vanish, and with just one change at $w$ the integral of $(x-w)g(x)$ could not vanish. We count changes on open intervals, ignoring values at single points.

By (5), $W$ is negative outside the two cuts within the support. Inside $(0,d)$ it is the upward quadratic $1+Q$. Thus four changes require a positive sign just inside both cuts and a strictly negative value at the vertex $v\in(0,d)$. With $r=f(d)/f(0)$ we obtain
\[
 v=-\frac{\alpha}{2\lambda}=\frac{1-r}{dr},\qquad
 0<r<1,\qquad d^2>\frac{1-r}{r}.
\]
The vertex inequality gives
\[
 1-C<\lambda(1+v^2)
 =\frac{d f(0)}{2}\left(r+\frac{(1-r)^2}{d^2r}\right)<\frac{d f(0)}2.
\]
Together with (2), this forces $d f(0)>5/4$.

\lead{A contradiction to variance one}Put $L=-\log r$. The chord of $\log f$ gives $f(du)\ge f(0)e^{-Lu}$ for $0<u<1$. Consequently
\[
 \int_0^1 e^{-Lu}\dd u\le\frac{C}{d f(0)}<\frac3{10}.
\]
At $L=3$ the integral is $(1-e^{-3})/3>3/10$, so $L>3$.

\newpage
Since $d^2>e^L-1$, the same chord bound on the second moment yields
\[
 1\ge \int_0^d x^2f(x)\dd x
 \ge d^3f(0)\int_0^1 u^2e^{-Lu}\dd u
 >\frac54(e^L-1)\int_0^1 u^2e^{-Lu}\dd u .
\]
For each $0<u<1$ the factor $(e^L-1)e^{-Lu}=e^{(1-u)L}-e^{-uL}$ increases with $L$. Replacing $L$ by 3 makes the last expression smaller, yet
\[
 \frac54(e^3-1)\frac{2-17e^{-3}}{27}
 >\frac54\cdot19\cdot\frac{2-17/20}{27}
 =\frac{437}{432}>1 ,
\]
using $e^3>20$. This contradiction proves $\nu=0$. Hence $\log f$ is affine on $(A,B)$.

\sect{5}{The optimizing family and endpoint limits}
\lead{Reduction to one variable}If $f$ were strictly increasing, its mean would exceed the midpoint of $(A,B)$ by pairing points equidistant from that midpoint. Thus $-A>B>d$. Reflection would give a strictly smaller interval probability since $f(-x)<f(x)$ on $(0,d)$. A constant density is also impossible. Then $\alpha=0$, the centered uniform law is symmetric, and $\int xg(x)\dd x=\int_0^d xf(x)\dd x>0$.

It follows that $f$ is proportional to $e^{-b x}$ for some $b>0$ on a bounded interval. The variable $b(X-A)$ has law $U_t$ with $t=b(B-A)$. Centering and scaling give $X$ the law of $(U_t-m_t)/s_t$. Every member of this family belongs to $\mathcal L$, and integrating its density gives the expression in (1). Attainment in $\mathcal L$ now proves the minimum and both directions of the equality statement. Since $d<B$ at every optimizer, $m_t+d s_t<t$. The remaining task is to prove uniqueness of $t$.

\lead{Endpoint behavior}Fradelizi \cite[Theorem 8, (6)]{F} applied to the even convex function $x^2$ gives $1\ge f(0)\int_{-a}^a x^2\dd x=1/(12 f(0)^2)$, with $a=1/(2f(0))$, for any law in $\mathcal L$. Thus $f(0)\ge1/\sqrt{12}$, attained by the standardized uniform. With $p=S(0)\ge1/e$, the tangent to $\log S$ at zero gives
\[
 \mathbb P(0<X<d)\ge p(1-e^{-d f(0)/p})\ge (1-e^{-ed/\sqrt{12}})/e .
\]
The middle expression increases in both $p$ and $f(0)$ by $e^z\ge1+z$. Comparing with the uniform at zero and (2) at infinity gives $C(d)/d\to1/\sqrt{12}$ as $d\downarrow0$ and $C(d)\to1/e$ as $d\to\infty$.

\newpage
\sect{6}{Uniqueness of the truncation parameter}
Write $x=t/2$ and set
\[
 a=x\coth x-1,\quad b=1-\frac{x^2}{\sinh^2 x},\quad s=\sqrt b,\quad
 r=\frac ba,\quad h=\frac{x}{\sinh^2 x},\quad F=\frac{e^a}{2\sinh x}.
\]
Here $a,b>0$ since $\tanh x<x<\sinh x$. We have $m_t=x-a$ and $s_t=s$. At any minimizing parameter the strict inequality $m_t+d s_t<t$ holds in a neighborhood. There the objective in (1) is $P(x,d)=F(1-e^{-ds})$. Differentiation gives
\[
 \frac{F'}F=-h,\quad xa'=a+b,\quad b'=2ha,\quad
 \frac{s'}s=\frac{h}{r},\quad xh=1-b.
\]
For $\psi(z)=z/(e^z-1)$ on $z>0$ it follows that
\begin{equation}
 \partial_x\log P(x,d)=\frac{s'}s\bigl(\psi(ds)-r\bigr).
\end{equation}
The function $\psi$ decreases from 1 to 0, with $z\psi'(z)/\psi(z)=1-z-\psi(z)<0$ because $z+\psi(z)=z/(1-e^{-z})>1$.

\lead{Two comparisons}For every $x>0$,
\begin{equation}
 x/\sinh x<r<1.
\end{equation}
For the upper bound expand $(a-b)\sinh^2 x=x\sinh(2x)/2+x^2-\cosh(2x)+1$. The terms through degree four cancel. The coefficient of $x^{2k}$ for $k\ge3$ is $(k/2-1)2^{2k}/(2k)!>0$.

The lower bound is equivalent to $\sinh^2 x+x\sinh x>x^2(1+\cosh x)$. Divide by $1+\cosh x$ and put $u=x/2$. We need $\sinh^2 u+u\tanh u>2u^2$, which follows from $\sinh u>u+u^3/6$ and $\tanh u>u-u^3/3$. For the latter, the derivative of the difference is $u^2-\tanh^2 u>0$.

\lead{The stationary equation}Define $z=z(x)>0$ by $\psi(z)=r$ and put $D(x)=z/s$. By (7) every minimizer must satisfy $D(x)=d$. To prove strict increase, set
\[
 Q=\frac{a'/a}{s'/s}=\frac{r(1+r)}{1-b}.
\]
Logarithmic differentiation gives $(1-z-r)z'/z=(2-Q)s'/s$ and therefore
\[
 \frac{D'}D=\frac{s'}s\frac{Q-1-r-z}{z+r-1}.
\]
The denominator is positive. By (8), $r^2>1-b$, so $Q>1+1/r$. Also
$r(r+z)=(z/(2\sinh(z/2)))^2<1$. Hence $Q>1+r+z$ and $D'>0$.

\newpage
\lead{Completion of Theorem 1}For every $d>0$, \S5 supplies a minimizing parameter, and it must solve $D(t/2)=d$. This proves surjectivity of $D$ without needing endpoint expansions. Strict increase gives uniqueness. All functions in the definition of $D$ are real analytic on their domains, including the inverse of $\psi$ since $\psi'<0$. Thus $t(d)=2D^{-1}(d)$ is real analytic with positive derivative and has range $(0,\infty)$.\fin

\sect{7}{Dependence of the sharp bound on the width}
The minimizing law varies from the standardized uniform to the centered exponential. Indeed $t(d)$ tends to zero as $d\downarrow0$ and to infinity as $d\to\infty$. At the first end $U_t/t$ converges to the uniform law on $(0,1)$, with convergence of the first two moments by boundedness. At the other end $U_t$ converges to the unit exponential, with $m_t,s_t\to1$.

\lead{Corollary}The sharp bound $C$ is real analytic, strictly increasing and strictly concave on $(0,\infty)$.

\lead{Proof}At $x=t(d)/2$ the strict interior condition gives $C(d)=P(x,d)$ locally along the minimizing curve, proving analyticity. Write $\psi(ds)-r=\psi(ds)-\psi(D(x)s)$. Differentiating (7) at fixed $d$ and then setting $D(x)=d$ gives
\[
 \partial_{xx}\log P=-\frac{s'}s\psi'(ds)sD'(x)>0.
\]
Hence $P_{xx}>0$ there, since $P_x=0$. Differentiating $P_x(x(d),d)=0$ and $C(d)=P(x(d),d)$ now gives
\[
 C'(d)=Fs e^{-ds}>0,\qquad C''(d)=-Fs^2e^{-ds}-\frac{P_{xd}^2}{P_{xx}}<0 .
\]
This proves the corollary.\fin

\begingroup\small
\lead{Contributions}Joshua Wicoff directed the research. OpenAI GPT Astra generated the mathematical argument, internal checks and manuscript. The proof has not been independently verified by a human.\par\endgroup
\begingroup\footnotesize
\renewcommand{\refname}\endgroup
\end{document}